\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\B}{B_{X^*}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\ext}{ext}
\DeclareMathOperator{\co}{co}
\DeclareMathOperator{\dist}{dist}
\newcommand{\Prob}{\mathcal P}

\title[Fr\'echet differentiability of bidual norms]
{Fr\'echet differentiability of bidual norms\\
and strong exposure in dual spaces}
\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{20 December 2026}

\begin{document}

\begin{abstract}
Let $X$ be a separable Banach space containing no isomorphic copy
of $\ell_1$. We prove that the bidual norm is Fr\'echet differentiable
on a dense $G_\delta$ subset of $X^{**}$. More generally, for every
nonempty weak$^*$ compact convex set $K\subset X^*$, the elements
of $X^{**}$ which strongly expose $K$ form a dense $G_\delta$ set.
It follows that every nonempty weak$^*$ compact subset of $X^*$ is
norm dentable.
\end{abstract}

\maketitle

\section{Introduction}

Zizler \cite[\S 9, Problem 14]{Z} asked whether the bidual norm of
a separable Banach space containing no isomorphic copy of $\ell_1$
has a point of Fr\'echet differentiability. The question also appears
in Fabian, Montesinos and Zizler \cite[Problem 8.5(b)]{FMZ}.
We answer this question affirmatively for the given norm.

We work over the real field until the last remark.
Let $K$ be a nonempty bounded subset of $X^*$. For $f\in X^{**}$
and $a>0$, put
\[
  p_K(f)=\sup_{z\in K} f(z),\qquad
  S_K(f,a)=\{z\in K:f(z)>p_K(f)-a\}.
\]
We say that $f$ \emph{strongly exposes} $K$ at $y\in K$ if every
sequence $(z_n)$ in $K$ with $f(z_n)\to p_K(f)$ converges in norm
to $y$. We call $K$ \emph{norm dentable} if it has slices $S_K(f,a)$
of arbitrarily small norm diameter.

\begin{theorem}\label{main}
Let $X$ be a separable Banach space containing no isomorphic copy
of $\ell_1$. If $K\subset X^*$ is nonempty, weak$^*$ compact and
convex, then the set of all $f\in X^{**}$ which strongly expose $K$
is a dense $G_\delta$ subset of $X^{**}$.
\end{theorem}

\begin{corollary}\label{norm}
Under the assumptions of Theorem~\ref{main}, the support function
$p_K$ is Fr\'echet differentiable on a dense $G_\delta$ subset of
$X^{**}$. In particular, this holds for the bidual norm of $X$.
\end{corollary}

\begin{corollary}\label{dent}
For a separable Banach space $X$, the following are equivalent.
\begin{enumerate}
\item[(i)] $X$ contains no isomorphic copy of $\ell_1$.
\item[(ii)] Every nonempty weak$^*$ compact subset of $X^*$ is norm
dentable.
\end{enumerate}
\end{corollary}

For the James tree space, H\'ajek, Montesinos and Zizler
\cite[Theorem 22(ii)]{HMZ} record the conclusion of
Theorem~\ref{main}. Corollary~\ref{dent} answers their Problem~4.
The implication
$\mathrm{(ii)}\Rightarrow\mathrm{(i)}$ is due to Talagrand, see
\cite[Theorem 21]{HMZ}.

We outline the proof of Theorem~\ref{main}. Suppose that all slices
defined by the functionals in some open ball have large diameter.
At an extreme point supported by a functional in the ball, one can
then approximate the point by averages of distant extreme points,
even inside an arbitrarily small weak$^*$ neighbourhood. The
difficulty is to repeat this approximation with the same finite
lists of separating vectors at many different points. A Baire category
argument allows us to choose the lists one at a time, keeping all
previous choices. The resulting finite arrays contradict Rosenthal's
$\ell_1$ theorem.

\section{Approximation at extreme points}

We write $\N=\{1,2,\ldots\}$ and denote the closed unit ball of a
Banach space $Y$ by $B_Y$. Throughout Sections~2--4, $X$ and $K$
satisfy the assumptions of
Theorem~\ref{main}. By scaling, we may suppose that $K\subset\B$.
We give $K$ its compact metrizable weak$^*$ topology. All distances
and diameters, unless otherwise indicated, are taken in norm.
We write $p=p_K$ and $S=S_K$.

For a compact metric space $T$, let $\Prob(T)$ denote the compact
space of Borel probability measures on $T$ with the topology of
convergence against continuous functions. The barycentre $b_\mu$
of $\mu\in\Prob(K)$ belongs to $K$ and satisfies
$b_\mu(x)=\int_K z(x)\,d\mu(z)$ for $x\in X$.

\begin{lemma}\label{bary}
Every $u\in X^{**}$ is of Baire class one on $K$ and
\begin{equation}\label{integral}
 u(b_\mu)=\int_K u(z)\,d\mu(z)\qquad(\mu\in\Prob(K)).
\end{equation}
If $u$ attains its supremum on $K$ at $v$, then $v$ is the
barycentre of a probability measure giving full measure to
$\{z\in\ext K:u(z)=p(u)\}$.
Moreover, if $y\in\ext K$ and $b_{\mu_n}\to y$ weak$^*$, then
$\mu_n\to\delta_y$ in $\Prob(K)$.
\end{lemma}

\begin{proof}
By the Odell--Rosenthal theorem \cite{OR}, there is a bounded
sequence $(x_n)$ in $X$ such that $z(x_n)\to u(z)$ for every
$z\in X^*$. This gives the first assertion by bounded convergence.
By the metrizable Choquet theorem \cite{P}, $v$ is the barycentre
of a probability measure carried by $\ext K$. Now \eqref{integral}
and $u\le p(u)$ on $K$ give the second assertion.

The only probability measure on $K$ with barycentre $y\in\ext K$
is $\delta_y$. Indeed, if such a measure were not a point mass,
some evaluation $z\mapsto z(x)$ would fail to be almost surely
constant, since a countable family of evaluations separates the
points of $K$. Splitting the measure at the mean of this evaluation
would express $y$ as a proper convex combination of two distinct
barycentres. Since the barycentre map into $K$ is continuous, every
cluster point of $(\mu_n)$ is $\delta_y$.
\end{proof}

For $y\in K$ put
\[
 N(y)=\{u\in X^{**}:u(z-y)\le 0\text{ for all }z\in K\}.
\]

\begin{lemma}\label{support}
Let $h\in X^{**}$, $y\in K$ and $a\ge 0$. Then
\begin{equation}\label{normal}
 \dist(h,N(y))\le a
 \quad\Longleftrightarrow\quad
 h(z-y)\le a\norm{z-y}\quad(z\in K).
\end{equation}
In this case there is $u\in N(y)$ with $\norm{u-h}\le a$.
If $a,b>0$ and $z\in S(h,ab)$, there are $v\in K$ and $w\in N(v)$
with $\norm{v-z}\le b$ and $\norm{w-h}\le a$.
\end{lemma}

\begin{proof}
The forward implication follows by taking the infimum over $N(y)$.
For the converse, we seek $q\in aB_{X^{**}}$ satisfying
$q(z-y)\ge h(z-y)$ for all $z\in K$. By weak$^*$ compactness
of this ball it suffices to solve finitely many of the inequalities.
If they are inconsistent for $z_1,\ldots,z_m$, the compact convex set
\[
 \big\{(q(z_j-y))_{j=1}^m:q\in aB_{X^{**}}\big\}
\]
is disjoint from $(h(z_j-y))_{j=1}^m+[0,\infty)^m$. Strict separation
gives nonnegative coefficients $\lambda_j$ with $\sum_j\lambda_j=1$
such that, for $z=\sum_j\lambda_j z_j$,
\[
 a\norm{z-y}=\sup_{\norm q\le a}q(z-y)<h(z-y).
\]
This is impossible since $z\in K$. Thus $u=h-q$ has the required
properties.

For the last assertion, apply Ekeland's variational principle
\cite{E} to $-h$ on the complete metric space $(K,\norm{\cdot})$,
with error $ab$ and distance bound $b$. We obtain $v\in K$ with
$\norm{v-z}\le b$ and $h(z'-v)\le a\norm{z'-v}$ for all $z'\in K$.
The first part gives $w$.
\end{proof}

Fix $g\in X^{**}$ and, for $r>0$, set
\[
 \lambda(y)=\dist(g,N(y)),\qquad
 E_r=\{y\in\ext K:\lambda(y)\le r\}.
\]

\begin{lemma}\label{baire}
For every $r>0$, $E_r$ is a nonempty $G_\delta$ subset of $K$.
\end{lemma}

\begin{proof}
Applying Lemma~\ref{support} to any $z\in S(g,r)$, with $a=r$
and $b=1$, we obtain a functional $w$ within distance $r$ of $g$
which attains its supremum on $K$. By Lemma~\ref{bary} it does so at
some extreme point. Hence $E_r$ is nonempty.

Fix a compatible metric $d$ on $K$. The nonextreme points form
the union over $n\ge1$ of the compact sets
$\{(u+v)/2:u,v\in K,\ d(u,v)\ge1/n\}$.
By \eqref{normal}, the set $\{y:\lambda(y)>r\}$ is the projection
onto the first coordinate of
\[
 \bigcup_{q\in\mathbb Q}\Big(
 \{(y,z)\in K^2:g(z)-g(y)>q\}
 \cap\{(y,z)\in K^2:r\norm{z-y}<q\}\Big).
\]
The first set in each
intersection is $F_\sigma$ by Lemma~\ref{bary} and the second is
$F_\sigma$ by lower semicontinuity of the norm. Projections of
$F_\sigma$ sets in $K^2$ are $F_\sigma$ by compactness. This proves
the assertion.
\end{proof}

The following is the geometric part of the proof. The closure of
the convex hull in \eqref{approx} is taken in norm.

\begin{lemma}\label{local}
Suppose that $R,\delta>0$ satisfy
\begin{equation}\label{large}
 \diam S(h,a)\ge\delta
 \qquad\text{whenever }\norm{h-g}<R\text{ and }a>0.
\end{equation}
Let $0<r<s<R$, $y\in E_r$ and let $U$ be a relatively weak$^*$
open neighbourhood of $y$ in $K$. Then
\begin{equation}\label{approx}
 y\in\overline{\co}^{\,\norm{\cdot}}
 \{v\in E_s\cap U:\norm{v-y}>\delta/4\}.
\end{equation}
\end{lemma}

\begin{proof}
We first take $U=K$. Fix $q\in X^{**}$ and $\varepsilon>0$.
Choose $u\in N(y)$ with $\norm{u-g}\le r$ by Lemma~\ref{support}.
Take $t>0$ so small that $h=u+tq$ satisfies $\norm{h-g}<s$.
Choose $a>0$ such that
\[
  \norm{h-g}+a<s,\qquad 2a<t\varepsilon,
\]
and put $b=\delta/24$. By \eqref{large} there is $z\in S(h,ab)$
with $\norm{z-y}>\delta/3$. By Lemma~\ref{support} there exist
$z'\in K$ and $w\in N(z')$ with
$\norm{z'-z}\le b$ and $\norm{w-h}\le a$. In particular,
\[
 \norm{z'-y}>\delta/4,\qquad \norm{w-g}<s.
\]
By Lemma~\ref{bary}, $z'$ is the barycentre of a probability
measure concentrated on extreme points maximizing $w$. At least
one such point $v$ satisfies $\norm{v-y}>\delta/4$, since the
closed ball of radius $\delta/4$ about $y$ is weak$^*$ closed and
convex. Thus $v\in E_s$ and
\[
 t q(v-y)=w(v-y)-u(v-y)+(h-w)(v-y)\ge -2a.
\]
It follows that $q(v)>q(y)-\varepsilon$. The Hahn--Banach
separation theorem proves \eqref{approx} for $U=K$.

Consequently there are finitely supported probability measures
$\mu_n$ on $\{v\in E_s:\norm{v-y}>\delta/4\}$ with
$\norm{b_{\mu_n}-y}\to0$. Since $y$ is extreme,
Lemma~\ref{bary} gives $\mu_n\to\delta_y$, so $\mu_n(U)\to1$.
For all large $n$, the normalized restriction of $\mu_n$ to $U$
has barycentre within $2(1-\mu_n(U))$ of $b_{\mu_n}$. This proves
\eqref{approx}.
\end{proof}

By approximating the coefficients of a finite convex combination
by rationals and repeating points, we may use arithmetic means in
Lemma~\ref{local}.

\section{Finite arrays}

We first prove a consequence of Rosenthal's $\ell_1$ theorem.
For positive integers $m_i$, write $A_i=\{0,1,\ldots,m_i\}$.
We denote the string of $k$ zeros by $0^k$, with $0^0$ the empty
string. For $y=(y_\alpha)_{\alpha\in\prod_{k=1}^n A_k}$, write
\[
 y_{i,j,\gamma}=y_{(0^{i-1},j,\gamma)}
 \quad\big(1\le i\le n,\ j\in A_i,\ 
       \gamma\in\textstyle\prod_{k=i+1}^n A_k\big).
\]
When $i=n$ the only choice of $\gamma$ is the empty string.

\begin{lemma}\label{array}
Let $c>0$ and let $\eta_i>0$ satisfy $\sum_{i\ge1}\eta_i<c/2$.
There is no sequence of positive integers $m_i$ and vectors
$x_{i,1},\ldots,x_{i,m_i}\in B_X$ with the following property.
For every $n\ge1$ there is an array
$(y_\alpha)_{\alpha\in\prod_{k=1}^n A_k}$ in $K$ such that, for
every $1\le i\le n$ and every $\gamma\in\prod_{k=i+1}^n A_k$,
\begin{align}
 \norm{\frac{1}{m_i}\sum_{j=1}^{m_i}y_{i,j,\gamma}
                 -y_{i,0,\gamma}}&\le\eta_i,\label{mean}\\
 (y_{i,j,\gamma}-y_{i,0,\gamma})(x_{i,j})&\ge c
                    \qquad(1\le j\le m_i).\label{gap}
\end{align}
\end{lemma}

\begin{proof}
Suppose such a sequence exists. Choose an array $y^{(n)}$ for
each $n$. We do not assume any compatibility between these arrays.
Let
\[
 L=\prod_{i\ge1}\{1,\ldots,m_i\},\qquad \Omega=\{0,1\}^{\N}
\]
with the respective products $\pi$ and $\beta$ of the uniform
probability measures on the factors. For $j\in L$ and $b\in\Omega$ put
\[
 \rho_i(b)=2b_i-1,\qquad
 Y_n(j,b)=y^{(n)}_{(j_1b_1,\ldots,j_nb_n)}.
\]
We claim that for $1\le i\le n$,
\begin{equation}\label{correlation}
 \int_{L\times\Omega}\rho_i(b)\,Y_n(j,b)(x_{i,j_i})\,
                         d(\pi\times\beta)(j,b)
 \ \ge\ \frac{c}{2}-\frac12\sum_{k<i}\eta_k
 \ \ge\ \frac{c}{4}.
\end{equation}
Indeed, replace the first $i-1$ indices of the array by zeros,
one at a time in increasing order. When replacing the $k$th index,
fix all pairs $(j_l,b_l)$ with $l\ne k$. The first $k-1$ indices
are already zero. With the remaining string $\gamma$ fixed, the
average over $(j_k,b_k)$ of the array entry before replacement is
\[
 \frac12 y^{(n)}_{k,0,\gamma}
   +\frac{1}{2m_k}\sum_{l=1}^{m_k} y^{(n)}_{k,l,\gamma}.
\]
By \eqref{mean} its distance from the entry after replacement is
at most $\eta_k/2$. Neither $\rho_i$ nor $x_{i,j_i}$ depends on
$(j_k,b_k)$. Thus the integral changes by at most $\eta_k/2$.
After all replacements the average over $b_i$ of the integrand is
\[
 \frac12\big(y^{(n)}_{i,j_i,\gamma}
             -y^{(n)}_{i,0,\gamma}\big)(x_{i,j_i})\ge c/2
\]
by \eqref{gap}. This proves \eqref{correlation}.

We now keep the choices of $j$ separate from the averaging over
$b$. Let $\mathcal M$ be the compact set of all probability measures
on $\Omega\times K$ with first marginal $\beta$. For $i\ge1$ put
\[
 F_i(j,\nu)=\int_{\Omega\times K}
             \rho_i(b)\,z(x_{i,j_i})\,d\nu(b,z)
       \qquad ((j,\nu)\in L\times\mathcal M).
\]
Each $F_i$ is continuous, since $j_i$ takes finitely many values
and, for each such value, the integrand is continuous. Also
$|F_i|\le1$.

We show that $F_i\to0$ pointwise. Fix $(j,\nu)$ and take any
subsequence of the indices. By Rosenthal's $\ell_1$ theorem
\cite{R}, it has a further subsequence $(i_k)$ for which
$(x_{i_k,j_{i_k}})$ is weakly Cauchy. The functions
$(b,z)\mapsto z(x_{i_k,j_{i_k}})$ then converge pointwise and,
by bounded convergence, in $L_2(\nu)$ to a function $H$.
Since the first marginal of $\nu$ is $\beta$, the functions
$(b,z)\mapsto\rho_i(b)$ are orthonormal in $L_2(\nu)$. Hence
\[
 |F_{i_k}(j,\nu)|\le
 \norm{z(x_{i_k,j_{i_k}})-H}_{L_2(\nu)}
       +|\langle H,\rho_{i_k}\rangle_{L_2(\nu)}|\longrightarrow0.
\]
This proves the claimed pointwise convergence.

For fixed $n$ and $j$, let $\nu_{n,j}\in\mathcal M$ be the law
of $(b,Y_n(j,b))$ under $\beta$. The map $j\mapsto\nu_{n,j}$
depends only on the first $n$ coordinates and is continuous.
Let $\sigma_n$ be the image of $\pi$ under
$j\mapsto(j,\nu_{n,j})$. Passing to a subsequence, we may suppose
that $\sigma_n$ converges weakly to a probability measure $\sigma$
on the compact metric space $L\times\mathcal M$. For every fixed
$i$, \eqref{correlation} gives
\[
 \int F_i\,d\sigma=\lim_n\int F_i\,d\sigma_n\ge c/4,
\]
as the estimate holds for every $n\ge i$. This contradicts bounded
convergence for the sequence $(F_i)$ with respect to $\sigma$.
\end{proof}

\section{Proof of the main result}

\begin{proof}[Proof of Theorem~\ref{main}]
For $\varepsilon>0$ let
\[
 \mathcal O_\varepsilon=
 \{f\in X^{**}:\diam S(f,a)<\varepsilon\text{ for some }a>0\}.
\]
This set is open, since $\norm{h-f}<a/4$ implies
$S(h,a/2)\subset S(f,a)$. The functionals strongly exposing $K$
form precisely $\bigcap_{n\ge1}\mathcal O_{1/n}$. Indeed, membership
in the intersection makes every maximizing sequence norm Cauchy,
with the same limit in the norm closed set $K$. Conversely, if the
slice diameters stay bounded away from zero as $a\downarrow0$, one
can choose two maximizing sequences staying a positive distance
apart.

It suffices by Baire's theorem to show that each $\mathcal O_\delta$
is dense. Otherwise we can fix $\delta>0$, $g\in X^{**}$ and $R>0$
such that \eqref{large} holds. Use the function $\lambda$ and the
sets $E_r$ of Section~2 for this $g$. Put $c=\delta/8$ and choose
$\eta_i>0$ with $\sum_{i\ge1}\eta_i<c/2$. Fix a countable norm dense
set $D\subset B_X$ and a countable base $\mathcal U$ for $K$
containing $K$ itself.

For $n\ge1$ let $d$ be a list of $n$ rows
\[
 d=\big((m_i,x_{i,1},\ldots,x_{i,m_i})\big)_{i=1}^n,
 \qquad m_i\in\N,\quad x_{i,j}\in D.
\]
Let $P_d$ be the set of all $y\in K$ for which there exists an
array as in Lemma~\ref{array} satisfying \eqref{mean} and
\eqref{gap} for these rows, with $y_{0^n}=y$. Put $P_\varnothing=K$.
There are only countably many lists. Each $P_d$ is compact. In
fact, the inequalities \eqref{mean} and \eqref{gap} are closed
conditions in a finite product of copies of $K$, by weak$^*$ lower
semicontinuity of the norm and continuity of evaluation at vectors
of $X$. Taking the coordinate $0^n$ gives a compact projection.
In particular, these sets have been fixed independently of $r$.

Choose $r\in(0,R)$ different from all the countably many numbers
\[
 \inf\{\lambda(y):y\in(\ext K\cap U)\setminus P_d\},
 \qquad U\in\mathcal U,\quad d\text{ a finite list},
\]
where $\inf\varnothing=+\infty$. This choice ensures that
\begin{equation}\label{enlarge}
 E_r\cap U\subset P_d\quad\Longrightarrow\quad
 E_s\cap U\subset P_d\text{ for some }s\in(r,R).
\end{equation}
Indeed, the inclusion on the left makes the corresponding infimum
at least $r$, and equality has been excluded.

We inductively choose lists $d_n$ of length $n$, each extending the
preceding list, and $U_n\in\mathcal U$ such that
\begin{equation}\label{induction}
 \varnothing\ne E_r\cap U_n\subset P_{d_n}.
\end{equation}
For $n=0$, take the empty list and $U_0=K$, using
Lemma~\ref{baire}. Suppose that \eqref{induction} holds and choose
$s\in(r,R)$ by \eqref{enlarge} so that $E_s\cap U_n\subset P_{d_n}$.

For any $y\in E_r\cap U_n$, Lemma~\ref{local} gives
$v_1,\ldots,v_m\in E_s\cap U_n$ such that
\[
 \norm{\frac1m\sum_{j=1}^m v_j-y}<\eta_{n+1},\qquad
 \norm{v_j-y}>\delta/4\quad(1\le j\le m).
\]
Choose $x_{n+1,j}\in D$ with $(v_j-y)(x_{n+1,j})\ge c$.
Set $v_0=y$. All $v_j$, including $v_0$, belong to $P_{d_n}$.
For each $0\le j\le m$ choose a witnessing array $a^j$ with
$a^j_{0^n}=v_j$. For $n=0$ this just means a single point $v_j$.
Define the new array by
\[
                 y_{(\alpha,j)}=a^j_\alpha
        \qquad\big(\alpha\in\textstyle\prod_{k=1}^n A_k,\
                       0\le j\le m\big).
\]
For each $i\le n$, fixing the last coordinate $j$ reduces
\eqref{mean} and \eqref{gap} to the corresponding conditions in
$a^j$. For $i=n+1$ they concern only $v_0,\ldots,v_m$ and hold by
construction. Thus $y\in P_{d'}$ for the list $d'$ obtained by
appending $(m,x_{n+1,1},\ldots,x_{n+1,m})$ to $d_n$.

It follows that the countably many compact sets $P_{d'}$ arising
from one-row extensions of $d_n$ cover $E_r\cap U_n$. The latter
space is a nonempty $G_\delta$ subset of a compact metric space,
by Lemma~\ref{baire}, and hence is a Baire space. Some $P_{d'}$
therefore contains a nonempty relatively open subset of $E_r\cap U_n$.
Taking $d_{n+1}=d'$ and a suitable $U_{n+1}\in\mathcal U$ contained
in $U_n$ gives \eqref{induction} at the next step.

The union of the lists now gives one infinite sequence of rows for
which every finite initial segment admits an array. This contradicts
Lemma~\ref{array} and proves the theorem.
\end{proof}

\section{Consequences}

\begin{proof}[Proof of Corollary~\ref{norm}]
Suppose that $f$ strongly exposes $K$ at $y$. For $h\ne0$, choose
$z_h\in S_K(f+h,\norm h^2)$. Writing $M=\sup_{z\in K}\norm z$,
we have
\[
 0\le p_K(f)-f(z_h)\le 2M\norm h+\norm h^2,
\]
so $\norm{z_h-y}\to0$ as $\norm h\to0$. Consequently
\[
 0\le p_K(f+h)-p_K(f)-h(y)
 \le \norm h\,\norm{z_h-y}+\norm h^2=o(\norm h).
\]
Thus $Dp_K(f)$ is the canonical image of $y$ in $X^{***}$.
Apply Theorem~\ref{main} and take $K=\B$ for the last assertion.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{dent}]
Assume (i) and let $A\subset X^*$ be nonempty and weak$^*$ compact.
Let $K$ be its weak$^*$ closed convex hull. This is a weak$^*$
compact set, and every $y\in K$ is the barycentre of a probability
measure on $A$. Indeed, the image of $\Prob(A)$ under the barycentre
map is compact, contains $\co A$ and is contained in $K$.
It follows from \eqref{integral} that $p_A(f)=p_K(f)$ for every
$f\in X^{**}$. Hence
\[
 S_A(f,a)=A\cap S_K(f,a)\qquad(a>0).
\]
Taking $f$ strongly exposing $K$ by Theorem~\ref{main} proves (ii).
The converse follows from \cite[Theorem 21]{HMZ}.
\end{proof}

\begin{remark}
The results hold for complex spaces with real Fr\'echet
differentiability and with $\operatorname{Re} f$ in the definitions
of support functions, slices and strong exposure. Indeed, taking
real parts identifies the underlying
real space of $X^*$ isometrically with $(X_{\R})^*$, preserving
the weak$^*$ topology. Applying the same identification once
more gives the corresponding real isometry of the biduals.

For completeness, suppose that $(x_n)$ in $X_{\R}$ is equivalent
to the real $\ell_1$ basis with lower bound $c>0$. Define
$T\colon\ell_1(\mathbb C)\to X$ by $Ta=\sum_n a_n x_n$. Then
\[
 \norm{Ta}+\norm{T\overline a}
 \ge 2c\max\{\norm{\operatorname{Re}a}_1,\norm{\operatorname{Im}a}_1\}
 \ge c\norm a_1.
\]
If $X$ contains no complex copy of $\ell_1$, $T$ cannot be bounded
below on any tail. Thus we can choose successive finitely supported
unit vectors $u_k$ in $\ell_1(\mathbb C)$ with $\norm{Tu_k}<c/2$.
For $a$ in their complex linear span, disjointness of the supports
gives $\norm{Ta}\le(c/2)\norm a_1$. The displayed inequality now
shows that $T$ is bounded below on the closed complex span of the
$\overline{u_k}$, a contradiction. The reverse implication follows
by restriction to real scalars.
\end{remark}

\section*{Acknowledgments}

GPT-Astra 6.3 generated the entire manuscript, including the mathematical
arguments, proofs and \LaTeX{} source. The author obtained the manuscript
only after an initial request to solve the problem and a series of
follow-up prompts. The author's role was limited to providing these
prompts. The author contributed no original mathematical work or text.

\end{document}